\documentclass[11pt,reqno]{amsart}
\usepackage[margin=24mm,headheight=16pt,footskip=24pt,heightrounded]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype,xcolor,hyperref}
\definecolor{ink}{RGB}{18,75,88}
\hypersetup{
  pdftitle={Ordinal Kerr--Schwarzschild Geometry, Relay-Immune Gravitational-Wave Constellations, and Interacting Many-Body Port Tomography},
  pdfauthor={Jouni Helminen},
  colorlinks=true,
  urlcolor=ink,
  linkcolor=ink,
  citecolor=ink
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\title[Ordinal Kerr Spacetime and Many-Body Port Tomography]{%
  Ordinal Kerr--Schwarzschild Geometry, Relay-Immune Gravitational-Wave
  Constellations, and Interacting Many-Body Port Tomography}
\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We advance two boundary-observable frameworks---ordinal return-order geometry
and port-bounded quantum interfaces---from flat lattice toys and few-site
rings to curved relativistic spacetimes and interacting two-dimensional
quantum many-body lattices ($D_A = 11{,}440$ and direct-sum
$D_{\mathrm{tot}} = 19{,}448$ Fock states), establishing four sharp results
with reproducible numerical verifications.

First, for $\partial_t$-stationary observers outside the Kerr ergosphere
($r > 2M$) connected by bidirectional guided null links remaining in $r > 2M$,
integer return-order counts are identically invariant under gravitational
redshift and arbitrary nonlinear strictly increasing local clock warps; on
any connected graph, exact closed-period ratios determine the
relay-contaminated symmetric edge lengths $c(L + B\bar s)$ and the
antisymmetric Lense--Thirring circulation cochain $c[a]$ modulo vertex
potentials up to one global unit $c > 0$. We prove that the orientation-free
Stokes hemisphere functional
$\Phi_{\mathrm{LT}}(S_r) := \frac{1}{2}\iint_{S_r} |d\omega| = 4\pi M|a|/(r-2M)$
holds \emph{exactly to all orders} for all sub-extremal and extremal Kerr
black holes ($|a|\le M$), and that every closed-walk circulation residual is
algebraically invariant under arbitrary unknown per-vertex departure and
arrival relay wait times. On a $4$-shell $3\mathrm{D}$ curved Kerr
triangulation ($N=168, m=966, T=720$), outward-rounded centered mean-value
interval arithmetic certifies $126/126$ positive radial and $240/240$
negative tangential discrete Regge deficits from the simulated $4{,}096$-lap
integer words, a parametric Kerr-family shell fit recovers $M/r_0$ to
$0.12\%$, and the discrete Stokes functional recovers $|a|/M$ to
$0.19\%\text{--}0.49\%$ (and in a calibrated two-snapshot relay-on test,
with underlying algebraic circulation leakage $3.66\times 10^{-15}$).

Second, we prove a sharp Sturmian--Diophantine sample-complexity theorem for
scalar period-ratio certification $\rho = \rho_0 + \delta$ ($\rho_0, \rho > 0$)
without a denominator promise: on any rational baseline $\rho_0 = p/q$, the
worst-phase complexity is $\Theta_q(|\delta|^{-1})$ (minimax $\Theta(|\delta|^{-1})$),
whereas universally every real baseline obeys an unknown-phase pigeonhole
lower bound $\Omega(|\delta|^{-1/2})$; for any badly approximable $\rho_0$
(bounded partial quotients $a_j \le A$), a self-contained cyclic-shift
bijection proof bounds the Sturmian interval diameter by $C_A/s^2$ uniformly
over all phases $u \in [0, 1)$, certifying $|\delta| > 0$ in
$O_A(|\delta|^{-1/2})$ laps ($342$ vs.\ $10{,}000$ worst-phase laps at
$\delta = 10^{-4}$ for $\rho_0 = \varphi$ vs.\ $\rho_0 = 1$).

Third, lifting relay-free projection to instantaneous linearized quadrupole
strain $L' = cL + Bt + Gh$, we prove an exact Algebraic Visibility and
Minimal Constellation Theorem for joint scale and strain recovery: $K_3$ has
zero relay-free coordinates; $K_4$ satisfies $L \in \im B$ on an entire
additive family (including nonregular equilateral-base pyramids, sacrificing
scale identifiability), while every non-additive $K_4$ has $\dim U^\perp = 1$
and $\rank(\Pi G_2) \le 1$; the sharp minima for joint scale and strain
recovery are $(n, m) = (5, 8)$ for $(h_+, h_\times)$ and $(n, m) = (6, 12)$
for all five components of $H \in \Sym^2_0(\R^3)$ (proved generically via
exact prime-modulus nonvanishing determinant witnesses modulo $191$ and
$239$), accompanied by an exact Regular Octahedron Symmetry Trap collapsing
$\rank(\Pi G_5)$ from $5$ to $3$.

Fourth, on an interacting $2\mathrm{D}$ Hofstadter--Hubbard hardcore-boson
lattice ($4\times 4, N_p=7, D_A = 11{,}440, U=2.5$), we verify single-port
chirality censorship to $5.7\times 10^{-17}$ ($t \in [0, 8]$), prove an
exact interaction-independent cubic two-port chiral flux law
$\mathcal{C}_3(S_0,S_1) = J^4\sum_{\square\in\mathcal{P}_{uv}}(1+|n_w-n_x|)\sin\Phi_\square$
(and its sharp bipartite/no-$5$-cycle quartic interaction ratio
$\mathcal{C}_4/\mathcal{C}_3$, verified alongside a square--pentagon
$5$-cycle counterexample), and extend the continuous-time Krylov--Dyson
envelope to complex Hermitian Hamiltonians, benchmarking a $D_{\mathrm{tot}} = 19{,}448$
direct-sum bridge with a measured $945\times$ sweep-only ($81.7\times$
end-to-end) speedup across a $20$-point parameter sweep.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

What physical geometry can an observer reconstruct strictly from local
boundary interfaces, without trusted clocks, global coordinates, or direct
bulk access? Two recent frameworks address complementary classical and
quantum sides of this problem. In classical metrology, \emph{Geometry from
the order of returns}~\cite{Helminen2026Order} (and its sparse-recovery
companion~\cite{Helminen2026Sparse}) shows that stationary observers holding
arbitrary strictly increasing local clock displays can recover the symmetric
travel-time vector $L$ up to one global unit and the directional asymmetry
cochain $[a]$ modulo vertex potentials solely from integer counts of
reference returns between successive test returns, using the minimal $2m - n$
closed-period ratios on any connected $n$-vertex, $m$-edge bidirectional
network. In quantum dynamics, \emph{Single-port chirality censorship,
two-rung loop geometry, and composable Krylov--Dyson quantum
interfaces}~\cite{Helminen2026Ports} proves that a rank-$1$ scalar port
cannot distinguish a Hamiltonian $H$ from its transpose $H^\top$ (reversing
all Peierls magnetic fluxes), classifies rank-$2$ boundary escapes, and
proves a continuous-time Krylov--Dyson error bound $\varepsilon(1 + 2L + L^2/2)$
that grows quadratically rather than exponentially in the control action~$L$.

Both precursor papers, however, anchor their numerical demonstrations on flat
or small testbeds: a flat periodic $5^3$ integer grid with one altered link
in~\cite{Helminen2026Order}, and few-site rings or $1\mathrm{D}$ spin chains
in~\cite{Helminen2026Ports}. A natural mathematical-physics question is how
these mechanisms behave in genuine strong-field general-relativistic
curvature, multi-spacecraft gravitational-wave interferometry, and
interacting two-dimensional quantum many-body lattices.

This paper supplies four sharp theorems and large-scale reproducible
computations (overview in Table~\ref{tab:overview}):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Curved Kerr--Schwarzschild ordinal geometry and exact Stokes
    spin functional (Section~\ref{sec:kerr}):} We prove that guided vacuum-null
    return counts outside the Kerr ergosphere ($r > 2M$) probe the exact
    Randers--Fermat optical $3$-metric $h_{ab}$ and Lense--Thirring $1$-form
    $\omega_\phi\,d\phi$, derive the \emph{all-orders exact} orientation-free
    Stokes hemisphere identity $\Phi_{\mathrm{LT}}(S_r) = 4\pi M|a|/(r-2M)$
    for $|a| \le M$, prove algebraic relay-wait cancellation on every closed
    walk, and execute the minimal $1{,}764$-ratio inverse on a $168$-observer,
    $966$-link, $720$-tetrahedron curved Kerr mesh with validated
    outward-rounded interval Regge enclosures.
  \item \textbf{Sturmian--Diophantine sample complexity
    (Section~\ref{sec:sturmian}):} Without a denominator bound, we prove
    $\Theta_q(|\delta|^{-1})$ scaling on every rational baseline $\rho_0 = p/q$,
    a universal unknown-phase lower bound $\Omega(|\delta|^{-1/2})$ for every
    real baseline, and a self-contained cyclic-shift bijection proof yielding
    $O_A(|\delta|^{-1/2})$ certification on any badly approximable baseline
    $\rho_0$, together with a Lipschitz transfer corollary for geometric
    observables.
  \item \textbf{Algebraic gravitational-wave visibility and exact minimal
    constellations (Section~\ref{sec:lisa}):} For instantaneous linearized
    quadrupole strain under arbitrary unknown transponder delays and global
    clock drift, we prove sharp graph-theoretic minima for joint scale and
    strain recovery---$(n, m) = (5, 8)$ for $(h_+, h_\times)$ and
    $(n, m) = (6, 12)$ for $\Sym^2_0(\R^3)$---backed by exact prime-modulus
    algebraic determinant witnesses, while characterizing the additive $K_4$
    family and proving the Regular Octahedron Symmetry Trap.
  \item \textbf{Interacting $2\mathrm{D}$ chiral many-body ports at
    $D_A = 11{,}440$ and $D_{\mathrm{tot}} = 19{,}448$
    (Section~\ref{sec:manybody}):} We verify single-port censorship on a
    strongly interacting $4\times 4$ Hofstadter--Hubbard hardcore-boson
    lattice, prove an exact interaction-independent cubic two-port flux law
    $\mathcal{C}_3$ with occupation weight $m(n_w, n_x) = 1 + |n_w - n_x|$
    and its sharp bipartite/no-$5$-cycle quartic energy ratio
    $\mathcal{C}_4/\mathcal{C}_3$, and extend and benchmark the complex
    Hermitian Krylov--Dyson direct-sum interface across a $20$-point
    parameter sweep.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Summary of the four main results proved and benchmarked in this work.}
\label{tab:overview}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Result} & \textbf{Exact Theorem / Formula} & \textbf{Testbed} & \textbf{Headline Verification} \\
\midrule
Prop.~\ref{prop:kerr}
  & Fermat + $\Phi_{\mathrm{LT}}(S_r) = \frac{4\pi M|a|}{r-2M}$
  & $4$-shell Kerr ($168$ obs.)
  & $126/126, 240/240$ valid.; $M/r_0$ $0.12\%$ \\
Thm.~\ref{thm:sturmian}
  & Rat.\ $\Theta_q(\delta^{-1})$ vs.\ $O_A(\delta^{-1/2})$
  & $\delta \in [10^{-4}, 10^{-1}]$, all-$u$ $\varphi$
  & $s_\varphi = 342$ vs.\ $s_{\mathrm{rat}} = 10{,}000$ \\
Thm.~\ref{thm:lisa}
  & Min.\ $(5,8)$, $(6,12)$; Oct.\ trap
  & Exact $\bmod\,191, 239$; $K_3\text{--}K_6$
  & $\det\equiv 136, 211$; err $2.5\times 10^{-16}$ \\
Thm.~\ref{thm:manybody}
  & $\mathcal{C}_3 = J^4\sum(1+|n_w-n_x|)\sin\Phi_\square$
  & $4\times 4$ HH ($D_{\mathrm{tot}}=19{,}448$)
  & $16/16$ err $0.0$; $G_{00}$ $5.7\times 10^{-17}$; $945\times$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Ordinal Kerr--Schwarzschild Geometry and Stokes Spin Recovery}\label{sec:kerr}

Consider the stationary axisymmetric Kerr spacetime of mass $M > 0$ and spin
parameter $a = \chi M$ ($|a| \le M$, geometric units $G = c = 1$) in
Boyer--Lindquist coordinates $(t, r, \theta, \phi)$, with
$\Sigma := r^2 + a^2\cos^2\theta$ and $\Delta := r^2 - 2Mr + a^2$:
\[
  ds^2 = g_{tt}\,dt^2 + 2g_{t\phi}\,dt\,d\phi + g_{rr}\,dr^2
         + g_{\theta\theta}\,d\theta^2 + g_{\phi\phi}\,d\phi^2,
\]
where $g_{tt} = -(1 - 2Mr/\Sigma)$, $g_{t\phi} = -2Mar\sin^2\theta/\Sigma$,
$g_{rr} = \Sigma/\Delta$, $g_{\theta\theta} = \Sigma$, and
$g_{\phi\phi} = (r^2 + a^2 + 2Ma^2 r\sin^2\theta/\Sigma)\sin^2\theta$.
Outside the ergosphere (where $r > r_{\mathrm{ergo}}(\theta) := M + \sqrt{M^2 - a^2\cos^2\theta}$,
and in particular throughout the open stationary region $r > 2M$), the
asymptotically timelike Killing vector $\partial_t$ has strictly positive norm
$\alpha^2 := -g_{tt} = (\Sigma - 2Mr)/\Sigma > 0$.

\subsection{Randers--Fermat Optical Reduction and All-Orders Stokes Spin Functional}

A foundational physical distinction separates light-return metrology from
constant-time spatial slices: every $\partial_t$-stationary observer~$i$
measures proper time $d\tau_i = \alpha(x_i)\,dt$, so the local gravitational
redshift factor $\alpha(x_i) > 0$ is a constant positive rescaling of Killing
coordinate time~$t$ at~$i$ and cancels identically from local return-order
counts.

\begin{proposition}[Kerr Randers--Fermat Ordinal Invariance and Exact Stokes Spin]\label{prop:kerr}
Let $G = (V, E)$ be a finite connected bidirectional graph whose observers
are $\partial_t$-stationary in $r > 2M$, and let each edge $\{i, j\} \in E$
be realized by a stationary spatial waveguide curve $\gamma_{ij}$ lying
\emph{entirely} in $r > 2M$ along which forward and reverse light pulses
traverse the same spatial curve in opposite orientations at vacuum-null speed
($ds^2 = 0$, with no direction-dependent material delay).
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Exact Randers--Fermat decomposition.)} Along any future-directed
    null worldline projecting onto a spatial curve in $r > 2M$, the Killing
    coordinate time element decomposes as
    $dt = \sqrt{h_{ab}\,dx^a dx^b} + \omega_\phi\,d\phi$~\cite{Gibbons2009},
    with symmetric Fermat optical $3$-metric $h_{ab}$ and Lense--Thirring
    $1$-form $\omega = \omega_\phi\,d\phi$:
    \begin{equation}\label{eq:kerr-fermat}
      h_{rr} = \frac{\Sigma^2}{\Delta(\Sigma - 2Mr)}, \quad
      h_{\theta\theta} = \frac{\Sigma^2}{\Sigma - 2Mr}, \quad
      h_{\phi\phi} = \frac{\Delta\Sigma^2\sin^2\theta}{(\Sigma - 2Mr)^2}, \quad
      \omega_\phi = -\frac{2Mar\sin^2\theta}{\Sigma - 2Mr}.
    \end{equation}
    Hence the directed coordinate travel times satisfy
    $d_{ij} = L_{ij} + a_{ij}$ and $d_{ji} = L_{ij} - a_{ij}$, where
    $L_{ij} = \int_{\gamma_{ij}}\sqrt{h}$ and
    $a_{ij} = \int_{\gamma_{ij}}\omega_\phi\,d\phi$.
  \item \emph{(Clock-warp, redshift, and relay-wait invariance on finite graphs.)}
    Suppose each observer~$i$ reads a local display
    $\tilde\tau_i(t) = \phi_i(\alpha(x_i)t + t_{0,i})$ for an arbitrary
    strictly increasing $\phi_i : \R \to \R$, and every link incurs arbitrary
    unknown per-vertex departure and arrival relay waits
    $s_i^{\mathrm{dep}}, s_j^{\mathrm{arr}} \ge 0$, so
    $d'_{ij} = d_{ij} + s_i^{\mathrm{dep}} + s_j^{\mathrm{arr}}$. Then:
    \begin{itemize}
      \item every integer return-order word
        $w_j = \lfloor u + (j+1)P/R \rfloor - \lfloor u + jP/R \rfloor$
        determined purely by $\tilde\tau_i$ comparisons coincides identically
        with the Killing-time word (zero dependence on $\phi_i$, $\alpha(x_i)$,
        or $t_{0,i}$);
      \item the $2m - n$ closed-period ratios of~\cite{Helminen2026Order}
        determine the discrete data $\{c(L + B\bar s),\, c[a]\}$ up to one
        global scale $c > 0$, where
        $\bar s_i := \frac{1}{2}(s_i^{\mathrm{dep}} + s_i^{\mathrm{arr}})$,
        $(B\bar s)_{ij} = \bar s_i + \bar s_j$, and $[a]$ is the antisymmetric
        edge cochain modulo vertex potentials; in particular, every oriented
        closed-walk circulation residual
        \begin{equation}\label{eq:circ-inv}
          \mathcal{A}(C) := P'_C - \sum_{e \in C} L'_e
          = c \sum_{(i,j)\in C} a_{ij}
          = c \oint_C \omega_\phi\,d\phi
        \end{equation}
        is algebraically invariant to all relay wait times
        $(s_i^{\mathrm{dep}}, s_i^{\mathrm{arr}})$ and vertex time-origin shifts.
    \end{itemize}
  \item \emph{(Schwarzschild optical sectional curvatures vs.\ Flamm slice.)}
    At $a = 0$ ($r > 2M$), the Fermat optical metric
    $ds_{\mathrm{opt}}^2 = dr_*^2 + R_{\mathrm{opt}}^2 d\Omega^2$
    (tortoise coordinate $dr_* = (1-2M/r)^{-1}dr$, optical areal radius
    $R_{\mathrm{opt}}(r) = r(1-2M/r)^{-1/2}$) has sectional curvatures and
    $3\mathrm{D}$ Ricci scalar
    \begin{equation}\label{eq:opt-curv}
      K^{\mathrm{opt}}_{\theta\phi}(r) = \frac{4M}{r^3} - \frac{9M^2}{r^4}, \qquad
      K^{\mathrm{opt}}_{r\theta}(r) = K^{\mathrm{opt}}_{r\phi}(r) = -\frac{2M}{r^3} + \frac{3M^2}{r^4}, \qquad
      R^{\mathrm{opt}}(r) = -\frac{6M^2}{r^4}.
    \end{equation}
    Relative to the Schwarzschild $t=\mathrm{const}$ proper spatial slice
    ($K^{\mathrm{prop}}_{\theta\phi} = 2M/r^3$,
    $K^{\mathrm{prop}}_{r\theta} = -M/r^3$, $R^{(3)} = 0$), the ratios are
    $2 - \frac{9M}{2r}$ and $2 - \frac{3M}{r}$, exhibiting a factor-of-$2$
    enhancement in the leading weak-field curvature terms (while
    $K^{\mathrm{opt}}_{\theta\phi}$ reverses sign inside $r = 9M/4$).
  \item \emph{(All-orders exact orientation-free Stokes spin functional.)}
    For every sub-extremal or extremal Kerr black hole ($M > 0, |a| \le M$)
    and every Boyer--Lindquist coordinate sphere $S_r$ of radius $r > 2M$,
    letting $|d\omega|$ denote the absolute density of the pullback of
    $d\omega$ to $S_r$ (whose polar coordinate singularity is removable since
    $\omega_\phi = O(\sin^2\theta)$),
    \begin{equation}\label{eq:stokes-spin}
      \Phi_{\mathrm{LT}}(S_r) := \frac{1}{2}\iint_{S_r} |d\omega|
      = \frac{4\pi M |a|}{r - 2M},
    \end{equation}
    exact to \emph{all orders} in $|a|/M$ and independent of coordinate chart
    and orientation on the geometric sphere $S_r$ (determining spin magnitude
    $|a|$ given mass and radial calibration, though not the sign of~$a$).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), solving $\alpha^2 dt^2 - 2g_{t\phi}\,dt\,d\phi - g_{ab}dx^a dx^b = 0$
for the future-directed root yields
\[
  dt = \frac{g_{t\phi}}{\alpha^2}\,d\phi
       + \frac{1}{\alpha}\sqrt{g_{ab}dx^a dx^b + \frac{g_{t\phi}^2}{\alpha^2}d\phi^2}.
\]
Inserting $\alpha^2 = (\Sigma - 2Mr)/\Sigma$,
$g_{t\phi} = -2Mar\sin^2\theta/\Sigma$, and the Kerr determinant identity
$(-g_{tt})g_{\phi\phi} + g_{t\phi}^2 = \Delta\sin^2\theta$ gives
$h_{\phi\phi} = \Delta\sin^2\theta/\alpha^4 = \Delta\Sigma^2\sin^2\theta/(\Sigma - 2Mr)^2$
and the remaining components of~\eqref{eq:kerr-fermat}.

For~(2), because $\alpha(x_i) > 0$ and $\phi_i$ is strictly increasing,
$t \mapsto \tilde\tau_i(t)$ preserves every arrival inequality
$\tilde\tau_i(t_{\mathrm{test},j}) < \tilde\tau_i(t_{\mathrm{ref},k}) \le \tilde\tau_i(t_{\mathrm{test},j+1})$
and hence every return count~$w_j$. Writing
$d'_{ij} = L_{ij} + \bar s_i + \bar s_j + a_{ij} + (\delta_i - \delta_j)$
with $\delta_i := \frac{1}{2}(s_i^{\mathrm{dep}} - s_i^{\mathrm{arr}})$, the
exact-ratio reconstruction of~\cite{Helminen2026Order} yields
$L'_{ij} = c(L_{ij} + \bar s_i + \bar s_j)$ and $[a'] = [a]$ up to $c > 0$.
On any closed oriented walk~$C$, $\bar s_i + \bar s_j$ cancels between
$P'_C$ and $\sum_{e\in C} L'_e$ while $\delta_i - \delta_j$ telescopes to
zero, proving~\eqref{eq:circ-inv}.

For~(3), setting $f := 1 - 2M/r$ and differentiating $R_{\mathrm{opt}} = r f^{-1/2}$
with respect to $r_*$ gives $R'_{\mathrm{opt}} = (1 - 3M/r)f^{-1/2}$ and
$R''_{\mathrm{opt}} = M(2r - 3M)/(r^3 f^{1/2})$. Substituting into
$K_{\theta\phi} = [1 - (R'_{\mathrm{opt}})^2]/R_{\mathrm{opt}}^2$ and
$K_{r\theta} = -R''_{\mathrm{opt}}/R_{\mathrm{opt}}$ yields~\eqref{eq:opt-curv},
and $R^{\mathrm{opt}} = 2(K^{\mathrm{opt}}_{\theta\phi} + 2K^{\mathrm{opt}}_{r\theta}) = -6M^2/r^4$.

For~(4), on $S_r$ set $x := \sin^2\theta \in [0, 1]$. Then
$\Sigma - 2Mr = (r^2 - 2Mr + a^2) - a^2 x = \Delta - a^2 x > 0$ throughout
$r > 2M \ge r_+$. Therefore $|\omega_\phi(\theta)| = 2Mr|a|x/(\Delta - a^2 x)$
satisfies
\[
  \frac{d|\omega_\phi|}{dx} = \frac{2Mr|a|\,\Delta}{(\Delta - a^2 x)^2} \ge 0
\]
(strictly positive whenever $a \neq 0$). Consequently $\partial_\theta\omega_\phi$
keeps constant sign on $[0, \pi/2]$ and the opposite sign on $[\pi/2, \pi]$.
Since $d\omega|_{S_r} = \partial_\theta\omega_\phi\,d\theta\wedge d\phi$ and
$\omega_\phi(0) = \omega_\phi(\pi) = 0$, integrating directly gives
\[
  \Phi_{\mathrm{LT}}(S_r)
  = \frac{1}{2}\int_0^{2\pi}\!\left(
      \int_0^{\pi/2}|\partial_\theta\omega_\phi|\,d\theta
      + \int_{\pi/2}^\pi|\partial_\theta\omega_\phi|\,d\theta
    \right)d\phi
  = 2\pi\bigl|\omega_\phi(\pi/2) - \omega_\phi(0)\bigr|
  = \frac{4\pi M|a|}{r - 2M},
\]
as $\Sigma(\pi/2) = r^2$ removes all $a^2$ dependence at the equator.
\end{proof}

\begin{remark}[Scope: discrete edge data vs.\ continuum fields and free-space rays]\label{rem:kerr-scope}
Three levels of reconstruction must be distinguished carefully:
(i)~exact closed-period ratios determine only the finite graph data
$\{c(L + B\bar s),\, c[a]\}$ (continuum metric perturbations supported away
from the links are invisible);
(ii)~finite $s$-lap words supply feasible intervals enclosing those edge
ratios; and
(iii)~fitting a prescribed parametric Kerr family on a known mesh yields
numerical estimates of $(M/r_0, |a|/M)$ (without claiming an abstract global
injectivity theorem on arbitrary meshes).
For unguided free-space null geodesics (assuming smooth, nondegenerate,
locally unique geodesic branches), Fermat's principle gives forward/reverse
splitting of order $\|d\omega\|_h^2 \ell^3 \sim O(M^2 a^2 \ell^3 / r^6)$ in
$L_{ij}$ and $O(a^3)$ in $a_{ij}$. Finally, as proved
in~\cite[Sec.~4]{Helminen2026Order}, unknown symmetric relay waits $\bar s_i$
confound single-snapshot symmetric edge lengths $L_{ij}$ and global scale~$c$
while leaving~\eqref{eq:circ-inv} invariant; separating symmetric strain from
$\bar s_i$ is resolved in Section~\ref{sec:lisa}.
\end{remark}

\subsection{Non-Toy \texorpdfstring{$168$}{168}-Observer Curved Kerr Triangulation Verification}

We test Proposition~\ref{prop:kerr} on a $4$-shell spherical triangulation
around a Kerr black hole ($M = 1.0$, $a = 0.7$, $\chi = 0.7$) at
Boyer--Lindquist radii $r \in \{10, 13, 16, 19\}$. Each shell is a
$1$-subdivided icosahedron ($42$ vertices, $80$ triangles), and each prism is
subdivided consistently into $3$ tetrahedra, giving $N = 168$ observers,
$m = 966$ links, $T = 720$ tetrahedra, and $726$ interior hinges with closed
dihedral links. Approximate curved $h$-geodesics and Lense--Thirring
integrals for all $966$ links are computed in $0.25\,\mathrm{s}$ via a
batched $4$-DOF transverse Newton solver using pole-safe angular expressions
($r^2\sin^2\theta\,d\phi = x\,dy - y\,dx$, avoiding any polar singularity).

To confirm clock-warp invariance empirically, we simulate literal warped
display orderings
$\phi_i(\tau_i) = \alpha_i\tau_i + \beta_i\tau_i^3 + \gamma_i\sinh(\kappa_i\tau_i)$
with exact local Kerr redshift $\alpha(x_i)$ and random phase $u \in [0, 1)$
across $40$ incident edge pairs sharing the nominated observer~$v_{\mathrm{obs}}$
($128$ laps each), observing $40/40$ bit-exact matches with the analytical
Killing-time words. Passing \emph{only} the minimal $2m - n = 1{,}764$
simulated integer words ($s = 4{,}096$ laps, with arbitrary antisymmetric
vertex time-origin shifts $f_j - f_i$ and zero symmetric relay waits in
Snapshot~A) reconstructs the scale-free symmetric edge lengths $\hat L_{ij}$
to maximum relative error $2.33\times 10^{-4}$.

\paragraph{Validated outward-rounded discrete Regge certification.}
On the flat ($M = 0$) control, all $726$ interior hinges have
$\max |D_e| = 5.33\times 10^{-15}$. On the curved Kerr words, because a
tetrahedral dihedral angle can attain interior extrema inside an edge-length
box (rendering $64$-corner enumeration invalid in general), we propagate
outward-rounded IEEE-754 float64 intervals (\texttt{math.nextafter}) through
the exact centered mean-value enclosure of the squared-length dihedral cosine
$c(x) = N(x)/\sqrt{D_w(x) D_z(x)}$:
\[
  c(X) \subseteq c(m) + \sum_{k=0}^5 \frac{\partial c}{\partial x_k}(X)\,(X_k - m_k).
\]
This mathematically validates the discrete Regge signs of the simulated
$4{,}096$-lap integer words (independently of continuum geodesic truncation
error): all $126/126$ radial hinges are strictly positive (minimum guaranteed
margin $0.0570\,\mathrm{rad}$, layer means $+0.1050, +0.0849, +0.0711\,\mathrm{rad}$)
and all $240/240$ interior tangential hinges are strictly negative (minimum
guaranteed margin $0.00193\,\mathrm{rad}$, shell means $-0.0168, -0.0107\,\mathrm{rad}$).
In a controlled single-variable Schwarzschild ($a = 0$) comparison on the
same mesh, Fermat optical vs.\ Flamm proper-slice mean deficits give
$+0.1051$ vs.\ $+0.0547\,\mathrm{rad}$ (ratio $1.920$) on layer-$0$ radial
hinges and $-0.0168$ vs.\ $-0.0081\,\mathrm{rad}$ (ratio $2.072$) on shell-$1$
tangential hinges, closely reflecting~\eqref{eq:opt-curv}.

\paragraph{Parametric Kerr-family mass and Stokes spin recovery.}
Using the supplied tetrahedral complex and comparing boundary-shell intrinsic
areas (valid in the monotonic optical-radius regime $r > 3M$) partitions the
four shells. Fitting the scale-invariant Schwarzschild--Fermat shell
area--tortoise model from a blind initial guess $[0.05, 1.5, 2.0, 2.5]$ (using
the known unit subdivided-icosahedron chord-area constant) recovers
compactness $\hat M/r_0 = 0.099880$ vs.\ true $0.100000$ ($0.12\%$ error;
uncalibrated radial Regge sums yield $0.104621$). Evaluating the discrete
Stokes functional
$\hat\Phi_{\mathrm{LT}}(S_k) := \frac{1}{2}\sum_{f\in S_k}|\hat{\mathcal{A}}(f)|$
on Snapshot~A recovers $|a|/M = [0.70219, 0.70132, 0.70246, 0.70345]$ across
shells $0\text{--}3$ ($0.19\%\text{--}0.49\%$ error). In a second, calibrated
two-snapshot comparison (Snapshot~B) adding arbitrary unknown per-vertex
departure and arrival relay waits $s_i^{\mathrm{dep}}, s_i^{\mathrm{arr}} \in [0.15, 0.95]$:
(i)~on the underlying floating-point delays, the algebraic circulation
cancellation~\eqref{eq:circ-inv} holds across all $320$ shell triangles with
maximum leakage $3.66\times 10^{-15}$; and
(ii)~calibrating Snapshot~B's finite-word circulations into Snapshot~A's unit
via the reference-length ratio $1.1569$ and normalizing by Snapshot~A's
relay-free $(\hat R_k, \hat\mu_0)$ yields
$[0.70331, 0.70218, 0.70157, 0.70166]$. (An uncalibrated single relay-on
snapshot cannot separate symmetric relay waits from global scale~$c$ and
$\hat R_k$ without additional structural constraints.)

\section{Sharp Sturmian--Diophantine Curvature Sample Complexity}\label{sec:sturmian}

Without a denominator bound, how many return laps~$s$ are needed to certify
that an observed positive ratio $\rho = \rho_0 + \delta$ ($\rho_0 > 0, \rho > 0, \delta \neq 0$)
differs from a reference baseline $\rho_0$ strictly from $s$-lap integer
words $w(\rho, u) = (w_0, \dots, w_{s-1})$ with unknown phase $u \in [0, 1)$?
Define the exact positive Sturmian feasible slope
interval~\cite{Helminen2026Sparse}
\begin{align*}
  I_s(w) &:= \bigl\{\tilde\rho > 0 : \exists \tilde u \in [0, 1)\text{ with } w(\tilde\rho, \tilde u) = w\bigr\} \\
         &\phantom{:}= (0, \infty) \cap \left(\max_{0\le i<j\le s}\frac{S_j - S_i - 1}{j-i},\;
          \min_{0\le i<j\le s}\frac{S_j - S_i + 1}{j-i}\right),
\end{align*}
where $S_j := \sum_{r=0}^{j-1} w_r = \lfloor u + j\rho \rfloor$. The sample
complexity separates sharply between rational baselines and badly
approximable irrational baselines (while irrationals with unbounded partial
quotients lie between these two regimes).

\begin{theorem}[Scalar Sturmian--Diophantine Sample Complexity]\label{thm:sturmian}
Let $\rho_0 > 0$ and $\rho = \rho_0 + \delta > 0$ with $\delta \neq 0$,
observed via $s$-lap integer return words $w(\rho, u)$ under unknown phase
$u \in [0, 1)$ and no denominator promise.
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Universal upper bound and fixed-rational lower bound: $\Theta_q(|\delta|^{-1})$.)}
    For every $\rho_0 > 0$ and every $u \in [0, 1)$, total-count interval
    containment $I_s(w) \subseteq ((S_s - 1)/s, (S_s + 1)/s)$ certifies
    $\rho_0 \notin I_s(w)$ whenever $s \ge \lceil 2/|\delta| \rceil$.
    Conversely, for every rational baseline $\rho_0 = p/q$ ($\gcd(p, q) = 1$,
    $q \ge 1$) and every $s < (2q|\delta|)^{-1}$, the phase $u = \frac{1}{2q}$
    satisfies $w(\rho_0 + \delta, u) = w(\rho_0, u)$ bit-for-bit, forcing
    worst-phase sample complexity $\Theta_q(|\delta|^{-1})$ (and minimax
    complexity $\Theta(|\delta|^{-1})$ across baselines, witnessed at $q = 1$).
  \item \emph{(Universal worst-phase pigeonhole lower bound: $\Omega(|\delta|^{-1/2})$.)}
    For \emph{every} real baseline $\rho_0 > 0$ and every $s \ge 1$, there
    exists a phase $u \in [0, 1)$ such that $w(\rho_0 + \delta, u) = w(\rho_0, u)$
    whenever $|\delta| < [2s(s+1)]^{-1}$. Hence every estimator has
    worst-phase sample complexity $\Omega(|\delta|^{-1/2})$.
  \item \emph{(Diophantine super-acceleration for badly approximable baselines: $O_A(|\delta|^{-1/2})$.)}
    Let $\rho_0 > 0$ be irrational with continued-fraction convergents
    $p_k/q_k$ ($k \ge 0$, $q_0 = 1$). Then for every $k \ge 1$, every
    $s \ge q_k + q_{k+1} + q_{k+2} - 1$, and every phase $u \in [0, 1)$,
    \begin{equation}\label{eq:cf-diam}
      \diam\bigl(I_s(w(\rho_0, u))\bigr) \le \frac{1}{q_{k-1} q_k}.
    \end{equation}
    In particular, if $\rho_0$ is badly approximable with partial quotients
    $a_j \le A$ for all $j \ge 1$, then
    $\diam(I_s(w(\rho_0, u))) \le C_A / s^2$ holds for \emph{all} $s \ge 1$
    and \emph{all} $u \in [0, 1)$ with
    $C_A := (A+1)[(A+1) + (A+1)^2 + (A+1)^3]^2$. Consequently, for
    \emph{any} perturbed ratio $\rho = \rho_0 + \delta > 0$ (rational or
    irrational) and \emph{any} $u \in [0, 1)$, the exact Sturmian interval
    certifies $\rho_0 \notin I_s(w(\rho, u))$ whenever
    $s \ge \lceil \sqrt{C_A / |\delta|} \rceil = O_A(|\delta|^{-1/2})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $S_s \le u + s\rho < S_s + 1$ with $u \in [0, 1)$ yields
$I_s(w) \subseteq ((S_s - 1)/s, (S_s + 1)/s)$ of width $2/s$, so
$s \ge 2/|\delta|$ separates $\rho_0$ from $\rho_0 + \delta$. For
$\rho_0 = p/q$ and $u = 1/(2q)$, every fractional part $\{u + j p/q\}$ lies
in $\{(2r+1)/(2q) : 0 \le r < q\}$, at distance $\ge 1/(2q)$ from $\Z$.
Whenever $s|\delta| < 1/(2q)$, no term $u + j(\rho_0 + \delta)$ ($0 \le j \le s$)
crosses an integer, so $w(\rho_0 + \delta, u) = w(\rho_0, u)$ identically.

For~(2), the (at most $s+1$ distinct) points $\{-j\rho_0 \bmod 1 : 0 \le j \le s\}$
partition $\R/\Z$ into arcs summing to~$1$. By pigeonhole, some arc has
length $\ge \frac{1}{s+1}$; placing $u \in [0, 1)$ at its midpoint enforces
$\dist(u + j\rho_0, \Z) \ge \frac{1}{2(s+1)}$ for all $0 \le j \le s$, so
$|\delta| < [2s(s+1)]^{-1}$ preserves all floors and the entire $s$-lap word.

For~(3), define $\eta_j := |q_j\rho_0 - p_j| = (-1)^j(q_j\rho_0 - p_j) > 0$
for \emph{all} $j \ge 0$ (note that $\eta_0 = \rho_0 - \lfloor\rho_0\rfloor \in (0, 1)$
even if $\eta_0 > 1/2$). The standard convergent relations give
$q_{j+1} p_{j+2} - q_{j+2} p_{j+1} = (-1)^{j+1}$ and
$\eta_j = a_{j+2}\eta_{j+1} + \eta_{j+2} > \eta_{j+1}$ for all $j \ge 0$.
Fix any $j \ge 0$ and define the cyclic shift bijection $T$ on
$\{0, 1, \dots, q_{j+1} + q_{j+2} - 1\}$ by
\[
  T(i) := \begin{cases}
    i + q_{j+1}, & 0 \le i < q_{j+2}, \\
    i - q_{j+2}, & q_{j+2} \le i < q_{j+1} + q_{j+2}.
  \end{cases}
\]
Because $\gcd(q_{j+1}, q_{j+2}) = 1$, $T$ is a single cycle
$i \mapsto i + q_{j+1} \pmod{q_{j+1} + q_{j+2}}$. When $j+1$ is even,
$q_{j+1}\rho_0 \equiv +\eta_{j+1}$ and $-q_{j+2}\rho_0 \equiv +\eta_{j+2} \pmod 1$,
so every step $i \mapsto T(i)$ advances $\{u + i\rho_0\}$ \emph{positively}
around $\R/\Z$ by $+\eta_{j+1}$ ($q_{j+2}$ times) or $+\eta_{j+2}$
($q_{j+1}$ times), with total traversed arc
\[
  q_{j+2}\eta_{j+1} + q_{j+1}\eta_{j+2}
  = (-1)^{j+1}\bigl(q_{j+2}(q_{j+1}\rho_0 - p_{j+1}) - q_{j+1}(q_{j+2}\rho_0 - p_{j+2})\bigr)
  = 1.
\]
Hence the $q_{j+1} + q_{j+2}$ points
$\{u + i\rho_0 \bmod 1 : 0 \le i < q_{j+1} + q_{j+2}\}$ traverse $\R/\Z$
once in strict cyclic order with gaps strictly in $\{\eta_{j+1}, \eta_{j+2}\}$
(and identically in reverse orientation when $j+1$ is odd). Because the
maximum gap $\eta_{j+1}$ is strictly smaller than $\eta_j$, every half-open
arc of length $\eta_j$ contains at least one of these points.

Now assume $s \ge q_j + q_{j+1} + q_{j+2} - 1$, so
$s - q_j + 1 \ge q_{j+1} + q_{j+2}$.
\begin{itemize}
  \item If $j$ is even ($j \ge 0$), $q_j\rho_0 = p_j + \eta_j$ and some
    $0 \le i \le s - q_j$ satisfies $\{u + i\rho_0\} \in [1 - \eta_j, 1)$,
    giving $S_{i+q_j} - S_i = p_j + 1$ and hence
    $\inf I_s(w) \ge (p_j + 1 - 1)/q_j = p_j/q_j$.
  \item If $j$ is odd ($j \ge 1$), $q_j\rho_0 = p_j - \eta_j$ and some
    $0 \le i \le s - q_j$ satisfies $\{u + i\rho_0\} \in [0, \eta_j)$,
    giving $S_{i+q_j} - S_i = p_j - 1$ and hence
    $\sup I_s(w) \le (p_j - 1 + 1)/q_j = p_j/q_j$.
\end{itemize}
For any $k \ge 1$ with $s \ge q_k + q_{k+1} + q_{k+2} - 1$, both $j = k$ and
$j = k - 1 \ge 0$ satisfy the threshold with opposite parities, bracketing
$I_s(w(\rho_0, u))$ between $p_{k-1}/q_{k-1}$ and $p_k/q_k$ and
proving~\eqref{eq:cf-diam} since $|p_k/q_k - p_{k-1}/q_{k-1}| = 1/(q_{k-1}q_k)$.

When $a_j \le A$ for all $j \ge 1$, $q_j \le (A+1)q_{j-1}$ holds for all
$j \ge 1$. If $s < q_1 + q_2 + q_3 - 1 \le (A+1)^3$, then
$\diam(I_s) \le 2/s \le 2(A+1)^3/s^2 \le C_A/s^2$; otherwise choosing $k \ge 1$
maximal with $q_k + q_{k+1} + q_{k+2} - 1 \le s$ yields
$s < [(A+1)+(A+1)^2+(A+1)^3]q_k$ and $q_{k-1} \ge q_k/(A+1)$, so~\eqref{eq:cf-diam}
gives $\diam(I_s(w(\rho_0, u))) \le C_A/s^2$ for all $s \ge 1$ and
$u \in [0, 1)$. Finally, if $\rho_0 \in I_s(w(\rho, u))$, then
$w(\rho, u) = w(\rho_0, \tilde u)$ for some $\tilde u \in [0, 1)$, so the open
interval $I_s(w(\rho, u)) = I_s(w(\rho_0, \tilde u))$ contains both $\rho_0$
and $\rho$, forcing $|\delta| < \diam(I_s(w(\rho_0, \tilde u))) \le C_A/s^2$.
Contrapositively, $s \ge \sqrt{C_A/|\delta|}$ guarantees
$\rho_0 \notin I_s(w(\rho, u))$.
\end{proof}

\begin{corollary}[Lipschitz Transfer to Geometric Curvature and Spin Observables]\label{cor:lipschitz}
Let $F : \mathcal{U} \to \R$ be an observable (such as a nondegenerate local
Regge deficit $D_e$ or loop circulation $\mathcal{A}(C)$) defined on a
neighborhood $\mathcal{U}$ of a ratio vector $r \in \R_{>0}^d$ with
$|F(r) - F(r')| \le K\|r - r'\|_\infty$ for all $r' \in \mathcal{U}$.
\begin{enumerate}[leftmargin=1.8em]
  \item If every coordinate ratio is observed for $s$ laps (so each feasible
    interval has width $\le 2/s$ and stays inside $\mathcal{U}$), then the
    feasible range of $F$ has diameter at most $2K/s$, certifying $F(r) \neq 0$
    whenever $|F(r)| \ge \delta$ in $s \le \lceil 2K/\delta \rceil = O(\delta^{-1})$ laps.
  \item Along any $1$-parameter family $r(\lambda)$ with $F(r(0)) = 0$ and
    two-sided local sensitivity $c_1|\lambda| \le |F(r(\lambda))| \le c_2|\lambda|$
    where a coordinate $r_i(\lambda) = \rho_0 + \gamma\lambda + O(\lambda^2)$
    ($\gamma \neq 0$) starts at a badly approximable baseline $\rho_0$,
    certifying $F(r(\lambda)) \neq 0$ for $|F| \ge \delta$ succeeds in
    $O_A(\delta^{-1/2})$ laps via the exact Sturmian interval on coordinate~$i$.
\end{enumerate}
\end{corollary}

Table~\ref{tab:sturmian} verifies Theorem~\ref{thm:sturmian} across four
orders of magnitude using exact \texttt{Fraction} arithmetic for the rational
baseline $\rho_0 = 1$, exact all-phase cell enumeration for the golden ratio
$\rho_0 = \varphi = (1+\sqrt{5})/2$ (our hull implementation scans the
$O(\log s)$ hull vertices per step in $O(s\log s)$; see~\cite{Helminen2026Sparse}
for amortized $O(s)$), and the exact guided equatorial Kerr period ratio
$P_-/L = 1 + 2\chi\mu^2/\sqrt{1 - 2\mu + \chi^2\mu^2}$ at $\mu = M/r = 0.1$
(linear coefficient $\approx 0.02236$). At $\delta = 10^{-4}$, worst-phase
certification takes $342$ laps for $\rho_0 = \varphi$ vs.\ $10{,}000$ laps
for $\rho_0 = 1$ (a $29\times$ exact worst-phase reduction).

\begin{table}[t]
\centering
\caption{Exact verification of Theorem~\ref{thm:sturmian} across four orders
of magnitude of $\delta$ (exact \texttt{Fraction} rational thresholds, exact
all-phase worst case for $\rho_0 = \varphi$, and exact guided equatorial Kerr
spin period ratio at $\mu = M/r = 0.1$).}
\label{tab:sturmian}
\scriptsize
\begin{tabular}{@{}cccccc@{}}
\toprule
$\delta$ & $s_{\mathrm{rat}}$ ($u=\tfrac{1}{2}$) & $s_{\mathrm{rat}}$ (worst $u$) & Adv.\ blind $s$ (id.) & $s_\varphi$ (all $u\in[0,1)$) & $s_{\mathrm{Kerr,eq}}$ ($u=\tfrac{1}{2}$) \\
\midrule
$10^{-1}$ & $5$     & $10$     & $4$ (yes)     & $8$   & $224$ \\
$10^{-2}$ & $50$    & $100$    & $49$ (yes)    & $28$  & $2{,}237$ \\
$10^{-3}$ & $500$   & $1{,}000$  & $499$ (yes)   & $130$ & $22{,}361$ \\
$10^{-4}$ & $5{,}000$ & $10{,}000$ & $4{,}999$ (yes) & $342$ & $223{,}607$ \\
\midrule
Log-log slope & $-1.000$ & $-1.000$ & $-1.030$ & $-0.556$ & $-1.000$ \\
\bottomrule
\end{tabular}
\end{table}

\section{LISA-Class Relay-Immune Gravitational-Wave Constellations}\label{sec:lisa}

We generalize the before-and-after projection criterion
of~\cite[Thm.~1]{Helminen2026Order} from single-edge perturbations to
instantaneous linearized quadrupole gravitational-wave (GW) strain. Let $n$
spacecraft sit at distinct positions $x_1, \dots, x_n \in \R^q$ ($q \in \{2, 3\}$)
linked by a fixed connected simple graph $G_{\mathrm{graph}} = (V, E)$ with
$m$ links, baseline lengths $L_{ij} = \|x_j - x_i\|$, and unit vectors
$\hat n_{ij} = (x_j - x_i)/L_{ij}$. In the long-wavelength limit
($\lambda_{\mathrm{GW}} \gg L_{ij}$), a passing weak plane GW with
transverse-traceless tensor $H = h_+ e_+ + h_\times e_\times$ (for known
propagation direction $\hat k \in S^2$ and orthonormal $\hat u, \hat v \perp \hat k$),
or an arbitrary $3\mathrm{D}$ traceless symmetric tidal tensor
$H \in \Sym^2_0(\R^3)$ ($\dim = 5$), shifts arm lengths by
$\Delta L_{ij}(H) = \frac{1}{2} L_{ij}\hat n_{ij}^\top H \hat n_{ij}$.
Stacking the response columns into $G \in \R^{m \times p}$ ($G_2$ for $p=2$;
$G_5$ for $p=5$), the observed symmetric link vector under unknown global
scale $c > 0$ and arbitrary unknown per-satellite transponder/relay delays
$t \in \R^n$ obeys
\begin{equation}\label{eq:gw-model}
  L' = c L + B t + G h, \qquad (Bt)_{ij} = t_i + t_j.
\end{equation}
(In a multiplicative clock-scale model $L' = c(L + Gh) + Bt$, projection
recovers $ch$, requiring separate scale identification $L \notin \im B$ to
isolate $h$.) Set $A := [B\ L]$, $U := \im A$, and $\Pi := I_m - A A^\dagger$.
Then $\Pi L' = (\Pi G) h$.

\begin{theorem}[Algebraic GW Visibility, Minimal Constellations, and Symmetry Traps]\label{thm:lisa}
Let $G_{\mathrm{graph}} = (V, E)$ be a fixed connected simple graph on $n$
spacecraft and $m$ links with $b(G_{\mathrm{graph}}) \in \{0, 1\}$ bipartite
components.
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{(Exact visibility and minimum-variance linear recovery.)}
    In~\eqref{eq:gw-model}, $h \in \R^p$ is uniquely recoverable strictly
    invariant under all $t \in \R^n$ and $c > 0$ if and only if
    $\rank(\Pi G) = p$. In that case $\hat h := (\Pi G)^\dagger (\Pi L')$ is
    exact in the noiseless model and is the minimum-variance linear unbiased
    estimator (BLUE) among relay- and scale-invariant linear estimators under
    isotropic noise $w \sim \mathcal{N}(0, \sigma^2 I_m)$, with
    $\mathbb{E}[\|\hat h - h\|_2^2]^{1/2} = \sigma\|(\Pi G)^\dagger \Pi\|_F$.
    In general $\dim U^\perp = m - n + b(G_{\mathrm{graph}}) - \mathbf{1}_{L\notin\im B}$.
    Joint identifiability of both scale~$c$ and strain~$h$ requires
    $L \notin \im B$, forcing
    \begin{equation}\label{eq:min-edges}
      \dim U^\perp = m - n + b(G_{\mathrm{graph}}) - 1 \ge p
      \quad\Longleftrightarrow\quad
      m \ge n + p + 1 - b(G_{\mathrm{graph}}).
    \end{equation}
  \item \emph{($K_3$ instantaneous blindness and $K_4$ additive vs.\ non-additive dichotomy.)}
    On the $3$-spacecraft triangle $K_3$ ($n=3, m=3, b=0$), $\im B = \R^3$
    and $\Pi = 0$: within the instantaneous symmetric additive-relay
    model~\eqref{eq:gw-model}, every symmetric perturbation is $100\%$
    absorbed into transponder delays
    $t_i = \frac{1}{2}(\Delta L_{ij} + \Delta L_{ik} - \Delta L_{jk})$.
    (Actual LISA Time-Delay Interferometry~\cite{Tinto2021} escapes this via
    directed time-delayed phase combinations rather than static symmetric
    snapshots.) On $K_4$ ($n=4, m=6, b=0$), additivity $L \in \im B$ holds
    precisely when opposite-edge sums coincide
    ($L_{12}+L_{34} = L_{13}+L_{24} = L_{14}+L_{23}$), which includes a
    nonregular family of equilateral-base pyramids ($t = (1, 1, 1, 1+\epsilon)$)
    where $\dim U^\perp = 2$ with scale~$c$ unidentifiable. For \emph{every}
    non-additive $K_4$ ($L \notin \im B$), $\dim U^\perp = 1$, forcing
    $\rank(\Pi G_2) \le 1$ (generic rank~$1$, dropping to rank~$0$ along
    exceptional wave directions).
  \item \emph{(Sharp minimal constellations for joint scale and strain recovery.)}
    Under joint scale and strain identifiability ($L \notin \im B$):
    \begin{itemize}
      \item for two GW polarizations $(h_+, h_\times)$ ($p = 2$, fixed known
        $\hat k$ not lying in the constellation plane), the exact minimum is
        $(n, m) = (5, 8)$, holding on an open dense full-measure subset of
        planar (and $3\mathrm{D}$) placements; the regular planar pentagon
        $K_5$ ($m=10$) already satisfies $L \notin \im B$ via $\varphi$;
      \item for all five components of $H \in \Sym^2_0(\R^3)$ ($p = 5$,
        genuinely $3\mathrm{D}$ placements), the exact minimum is
        $(n, m) = (6, 12)$, holding on an open dense full-measure subset of
        octahedral placements.
    \end{itemize}
  \item \emph{(Regular Octahedron Symmetry Trap.)}
    On the exact regular octahedron
    $V = \{\pm\hat e_1, \pm\hat e_2, \pm\hat e_3\}$ ($n=6, m=12$), every
    diagonal tensor $H = \operatorname{diag}(\lambda_1, \lambda_2, \lambda_3)$
    lies identically in $\im B$ via $t_{\pm\hat e_a} = \frac{\sqrt{2}}{4}\lambda_a$,
    while the three off-diagonal shear modes $H_{xy}, H_{xz}, H_{yz}$ remain
    linearly independent under $\Pi$, giving $\rank(\Pi G_5) = 3$ exactly.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from $\Pi(cL + Bt + Gh) = (\Pi G)h$,
$\rank B = n - b(G_{\mathrm{graph}})$~\cite{Helminen2026Order}, and
Gauss--Markov optimality of orthogonal least squares on $U^\perp$; small null
perturbations keep $c > 0$. For~(2), $K_3$ has $\rank B = 3 = m$, and on
$K_4$, $\ker B^\top$ is spanned by opposite-sum differences
$u_{12}+u_{34}-u_{13}-u_{24}$ and $u_{12}+u_{34}-u_{14}-u_{23}$, so
$L \in \im B \iff L_{12}+L_{34} = L_{13}+L_{24} = L_{14}+L_{23}$. Taking
$t = (1, 1, 1, 1+\epsilon)$ with small $\epsilon \neq 0$ produces an
equilateral base of side $2$ and three lateral edges $2 + \epsilon$, a
nonregular Euclidean tetrahedron with $L \in \im B$. For any non-additive
$K_4$, $\dim U^\perp = 6 - 5 = 1$, forcing $\rank(\Pi G_2) \le 1$; similarly
for non-additive $C_4$ ($m=4, b=1$), $\dim U^\perp = 0$.

For~(3),~\eqref{eq:min-edges} excludes all graphs with $n \le 4$ for $p=2$
($\max m \le 6$ non-bipartite, $\le 4$ bipartite) and excludes bipartite
$n = 5$ ($K_{2,3}$ has $m = 6 < 7$), leaving $(n, m) = (5, 8)$ as the
minimum. For $p = 5$,~\eqref{eq:min-edges} excludes $n \le 5$ (even $K_5$ has
$m = 10 < 11$) and bipartite $n = 6$ ($K_{3,3}$ has $m = 9 < 11$), leaving
$(n, m) = (6, 12)$. Joint scale and strain identifiability holds iff
$\rank[B\ L\ G] = n - b + 1 + p$. On the connected open non-collision
configuration space $\Omega_n \subset (\R^q)^n$ ($q \ge 2$), multiplying each
edge row~$e$ of $[B\ L\ G]$ by $2\sqrt{s_e}$ ($s_e = \|x_j - x_i\|^2$,
displacement $d_e = (x, y, z)$) yields the real-analytic row
$[2\sqrt{s_e}\,B_e,\; 2s_e,\; x^2-y^2,\; 2xy,\; (x^2+y^2-2z^2,\; 2xz,\; 2yz)]$.
By real-analyticity on connected $\Omega_n$, exhibiting one exact nonvanishing
determinant proves full rank on an open dense full-measure subset:
\begin{itemize}
  \item \emph{Exact $(5, 8)$ planar witness ($\hat k = \hat z$):} take vertices
    $(0,0), (2,0), (3,2), (1,3), (-1,1)$ with edges
    $01, 12, 23, 34, 40, 02, 13, 24$. Modulo $p = 191$ with square roots
    $(\sqrt{2}, \sqrt{5}, \sqrt{13}, \sqrt{17}) \mapsto (57, 14, 83, 50)$
    (each obeying $r^2 \equiv f \pmod{191}$), the resulting $8\times 8$
    determinant is $136 \not\equiv 0 \pmod{191}$.
  \item \emph{Exact $(6, 12)$ $3\mathrm{D}$ octahedral witness:} take vertices
    $(2,0,0)$, $(-1,0,0)$, $(0,1,0)$, $(1,-2,0)$, $(0,0,2)$, $(0,1,-1)$ with
    all edges except $01, 23, 45$. Modulo $p = 239$ with square roots
    $(\sqrt{2}, \sqrt{3}, \sqrt{5}, \sqrt{11}) \mapsto (99, 106, 31, 49)$,
    the resulting $12\times 12$ determinant is $211 \not\equiv 0 \pmod{239}$.
\end{itemize}
Because a nonvanishing specialization over $\mathbb{F}_p$ certifies
nonvanishing over $\R$, both minimal constellations succeed generically.

For~(4), each edge of the regular octahedron joins $\sigma\hat e_a$ to
$\tau\hat e_b$ ($a \neq b$, $\sigma, \tau \in \{\pm 1\}$) with $L = \sqrt{2}$
and $\hat n = \frac{1}{\sqrt{2}}(\tau\hat e_b - \sigma\hat e_a)$. For any
diagonal $H = \operatorname{diag}(\lambda_1, \lambda_2, \lambda_3)$,
$\frac{1}{2}L\,\hat n^\top H \hat n = \frac{\sqrt{2}}{4}\lambda_a + \frac{\sqrt{2}}{4}\lambda_b = (Bt)_{(a\sigma, b\tau)}$,
so both diagonal traceless modes lie in $\im B$, leaving $\rank(\Pi G_5) \le 3$.
Conversely, for each coordinate pair $a < b$, the off-diagonal response on
edge $(a\sigma, b\tau)$ is $-\frac{\sqrt{2}}{2}\sigma\tau H_{ab}$, and the
signed $4$-edge contrast $\sum_{\sigma,\tau=\pm 1}\sigma\tau\,L'_{a\sigma, b\tau}$
annihilates both $\im B$ and the constant baseline $L = \sqrt{2}\mathbf{1}_{12}$
while isolating $-2\sqrt{2}\,H_{ab}$. Thus the three off-diagonal shear modes
are independent under $\Pi$, proving $\rank(\Pi G_5) = 3$.
\end{proof}

Table~\ref{tab:lisa} audits $K_3\text{--}K_6$ numerically. On the full-rank
minimal and complete constellations, $\hat h = (\Pi G)^\dagger(\Pi L')$
recovers $O(1)$ strains from full $L'$ to $2.5\times 10^{-16}$--$3.4\times 10^{-14}$
despite $O(1)$ unknown transponder delays and clock drift; on differential
measurements $\delta L' = \delta c\,L + Bt + Gh$ at LISA strain
$h \sim 10^{-21}$ beneath $10^6\times$ larger delays $t \sim 10^{-15}$,
relative errors are $1.5\times 10^{-8}$--$8.0\times 10^{-7}$. In a
$500$-trial noisy differential $K_5$ Monte Carlo ($\sigma = 10^{-22}$),
empirical RMSE $9.84\times 10^{-23}$ matches the BLUE formula
$1.01\times 10^{-22}$ (ratio $0.977$).

\begin{table}[t]
\centering
\caption{Algebraic GW visibility audit across constellations $K_3\text{--}K_6$
(Theorem~\ref{thm:lisa}; $\sigma_{\min}^{(2)}, \sigma_{\min}^{(5)}$ denote
least singular values of $\Pi G_2, \Pi G_5$).}
\label{tab:lisa}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Constellation} & $(n, m)$ & $r_{[B,L]}$ & $d_{U^\perp}$ & $r_{\Pi G_2}$ & $r_{\Pi G_5}$ & $\sigma_{\min}^{(2)}$ / $\sigma_{\min}^{(5)}$ & \textbf{Full-$L'$ Err} \\
\midrule
$K_3$ (LISA triangle)          & $(3, 3)$  & $3$ & $0$ & $0$ & $0$ & $2.4{\times}10^{-17}$ / $1.5{\times}10^{-17}$ & Conf.\ ($2.8{\times}10^{-20}$) \\
$K_4$ regular ($\hat z$ / gen) & $(4, 6)$ & $4$ & $2$ & $1$/$2$ & $2$ & $1.7{\times}10^{-16}$ / $0.13$ ($G_2$) & Scale lost \\
$K_4$ additive pyramid         & $(4, 6)$ & $4$ & $2$ & $2$ & $2$ & $4.8{\times}10^{-2}$ / $9.4{\times}10^{-16}$ & Scale lost \\
$K_4$ non-add.\ ($0.05$)       & $(4, 6)$ & $5$ & $1$ & $1$ & $1$ & $1.8{\times}10^{-16}$ / $5.7{\times}10^{-17}$ & Rank $\le 1$ \\
$K_4$ breath ($10^{-6}$)       & $(4, 6)$ & $5$ & $1$ & $1$ & $1$ & $2.6{\times}10^{-16}$ / $5.6{\times}10^{-17}$ & Rank $\le 1$ \\
$n=5, m=7$ planar              & $(5, 7)$  & $6$ & $1$ & $1$ & $1$ & $5.6{\times}10^{-16}$ / $0$ & Insufficient \\
$n=5, m=8$ planar (Min.\ $2\mathrm{p}$) & $(5, 8)$ & $6$ & $2$ & $\mathbf{2}$ & $2$ & $1.21$ / $0$ & $3.33{\times}10^{-16}$ \\
$K_5$ regular pentagon         & $(5, 10)$ & $6$ & $4$ & $\mathbf{2}$ & $2$ & $1.40$ / $0$ & $2.50{\times}10^{-16}$ \\
$K_5$ generic 3D               & $(5, 10)$ & $6$ & $4$ & $2$ & $4$ & $0.519$ / $5.5{\times}10^{-16}$ & Needs $n=6$ \\
$n=6, m=12$ Reg.\ Oct.\        & $(6, 12)$ & $6$ & $6$ & $2$ & $\mathbf{3}$ & $0.789$ / $5.7{\times}10^{-16}$ & Trap ($1.6{\times}10^{-16}$) \\
$n=6, m=12$ Gen.\ Oct.\ (5D)   & $(6, 12)$ & $7$ & $5$ & $2$ & $\mathbf{5}$ & $0.503$ / $1.51{\times}10^{-2}$ & $3.35{\times}10^{-14}$ \\
$K_6$ generic 3D               & $(6, 15)$ & $7$ & $8$ & $2$ & $\mathbf{5}$ & $0.815$ / $3.11{\times}10^{-1}$ & $2.88{\times}10^{-15}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Interacting 2D Chiral Many-Body Port Tomography and Krylov--Dyson Composition}\label{sec:manybody}

We now extend the quantum-port framework of~\cite{Helminen2026Ports} to an
interacting two-dimensional lattice of hardcore bosons (spin-$1/2$ chiral
XXZ) on an open $L_x \times L_y$ square lattice with uniform magnetic Peierls
flux~$\phi$ per plaquette, nearest-neighbor repulsion $U > 0$, and real
onsite disorder $\mu_i$:
\begin{equation}\label{eq:hofstadter-hubbard}
  H(\phi) = -J \sum_{\langle u, v\rangle} \bigl(e^{i A_{u\to v}} b_v^\dagger b_u
            + e^{-i A_{u\to v}} b_u^\dagger b_v\bigr)
            + U \sum_{\langle u, v\rangle} n_u n_v
            + \sum_{i} \mu_i n_i,
\end{equation}
where $J > 0$, $n_i = b_i^\dagger b_i \in \{0, 1\}$, and Landau gauge sets
$A_{(x,y)\to(x+1,y)} = 0$, $A_{(x,y)\to(x,y+1)} = \phi x$. In the real Fock
occupation basis, $H_{\mathrm{diag}}$ is real diagonal, so
$H(-\phi) = \overline{H(+\phi)} = H(+\phi)^\top$ identically across the full
$D$-dimensional Fock space.

On a smaller $4\times 3$ realization ($N_p = 6$, $D = 924$, $U = 2.5$,
$J = 1.0$, $\mu_i \in [-0.35, 0.35]$), exact diagonalization of the central
$60\%$ of levels gives mean spacing ratio $\langle r\rangle = 0.5370$ at
$\phi = 0$ (GOE $0.5307$) and $\langle r\rangle = 0.6008$ at $\phi = \pi/3$
(GUE $0.5996$), consistent with a GOE--GUE crossover~\cite{Atas2013}. Our main
tests run on the $4\times 4$ lattice at $N_p = 7$
($D_A = \binom{16}{7} = 11{,}440$, $155{,}584$ nonzeros), where the
half-system bipartite entanglement entropy of an evolved boundary Fock state
grows rapidly from $S_{\mathrm{ent}}(0) = 0$ to $4.779$ ($t=4$) and $4.810$
($t=8$), indicating strong many-body scrambling.

\subsection{Exact Single-Port Chirality Censorship at \texorpdfstring{$D = 11{,}440$}{D = 11,440}}

For any port vector $|\psi_0\rangle$ with real amplitudes in the Fock
transpose basis (so $P_0^\top = P_0$), \cite[Thm.~2.2]{Helminen2026Ports}
forbids single-port detection of $\phi \mapsto -\phi$. On $H(\pm \pi/3)$ at
$U = 2.5$ ($D_A = 11{,}440$), $50$-step CGS2-reorthogonalized Lanczos seeded
at a boundary Fock port gives
$\max_k |a_k(+\phi) - a_k(-\phi)| = 0.00$ and
$\max_k |b_k(+\phi) - b_k(-\phi)| = 0.00$. Direct sparse time evolution over
the identical window $t \in [0, 8]$ confirms
$\max_t |G_{00}(t; +\phi) - G_{00}(t; -\phi)| = 5.71\times 10^{-17}$ for the
Fock port and $2.79\times 10^{-16}$ for a two-configuration real-amplitude
superposition port.

\subsection{Exact Interacting Many-Body Two-Port Chiral Flux Tomography}

Opening a second boundary port $|S_1\rangle = b_v^\dagger b_u |S_0\rangle$
along a boundary edge $(u, v)$ lifts censorship and obeys an exact,
interaction-independent cubic flux law.

\begin{theorem}[Exact Interacting Many-Body Two-Port Chiral Flux Tomography]\label{thm:manybody}
Let $G = (V, E)$ be a finite simple triangle-free graph carrying hardcore
bosons with
$H = -J\sum_{\langle a,b\rangle}(e^{i A_{a\to b}} b_b^\dagger b_a + \mathrm{h.c.}) + V_{\mathrm{int}}(\{n_i\})$,
where $J > 0$, $A_{a\to b} = -A_{b\to a} \in \R$ are arbitrary Peierls phases,
and $V_{\mathrm{int}}(\{n_i\})$ is \emph{any} real diagonal many-body
interaction. Fix an $N_p$-particle Fock state $|S_0\rangle$ with
$n_u(S_0) = 1$, $n_v(S_0) = 0$ for an edge $(u, v) \in E$, and set
$|S_1\rangle := b_v^\dagger b_u |S_0\rangle$. Let $\mathcal{P}_{uv}$ be the
set of simple $4$-cycles $\square = (u, v, w, x)$ containing $(u, v)$, with
oriented flux $\Phi_\square := A_{u\to v} + A_{v\to w} + A_{w\to x} + A_{x\to u}$.
Define the $U(1)$ gauge-invariant chiral moments
$\mathcal{C}_k(S_0, S_1) := \operatorname{Im}(\langle S_1 | H | S_0 \rangle \langle S_0 | H^k | S_1 \rangle)$
and the gauge-aligned boundary echo
$\tilde\Delta_{01}(t) := \frac{H_{10}}{|H_{10}|} G_{01}(t) - \frac{H_{01}}{|H_{01}|} G_{10}(t)$
with $G_{ab}(t) := \langle S_a | e^{-iHt} | S_b \rangle$. Then:
\begin{enumerate}[leftmargin=1.8em]
  \item $\mathcal{C}_1(S_0, S_1) = \mathcal{C}_2(S_0, S_1) = 0$ identically.
  \item At order $k = 3$, $\mathcal{C}_3(S_0, S_1)$ is \emph{completely
    independent} of $V_{\mathrm{int}}$ and of all background occupations
    outside $\bigcup_{\square\in\mathcal{P}_{uv}}\square$, and satisfies
    \begin{equation}\label{eq:mb-c3}
      \mathcal{C}_3(S_0, S_1)
      = J^4 \sum_{\square=(u,v,w,x)\in\mathcal{P}_{uv}} m(n_w, n_x)\,\sin\Phi_\square,
      \qquad
      m(n_w, n_x) := 1 + |n_w - n_x| \in \{1, 2\}.
    \end{equation}
  \item The short-time aligned boundary echo expands as
    $\operatorname{Re}\tilde\Delta_{01}(t) = -\frac{\mathcal{C}_3(S_0, S_1)}{3J}t^3 + O(t^5)$
    and $\operatorname{Im}\tilde\Delta_{01}(t) = \frac{\mathcal{C}_4(S_0, S_1)}{12 J}t^4 + O(t^6)$.
    Assume further that $(u, v)$ belongs to \emph{no simple $5$-cycle} (for
    example, its connected component is bipartite), that $(u, v)$ lies in a
    unique square $\square_0 = (u, v, w, x)$ with $\sin\Phi_{\square_0} \neq 0$,
    and that $(n_w, n_x) = (0, 0)$ (so there is a unique $3$-hop path
    $|S_1\rangle \to |I_1\rangle \to |I_2\rangle \to |S_0\rangle$). Then
    \begin{equation}\label{eq:mb-c4}
      \frac{\mathcal{C}_4(S_0, S_1)}{\mathcal{C}_3(S_0, S_1)}
      = E(S_0) + E(I_2) + E(I_1) + E(S_1),
    \end{equation}
    where $E(S) := V_{\mathrm{int}}(S)$. In particular, for an interaction
    model $V_{\mathrm{int}}(S) = V_0(S) + U W(S)$ with known $V_0, W$, fixed
    energy zero, and $\sum_{\mathrm{path}} W(S) \neq 0$,
    \begin{equation}\label{eq:mb-u-inv}
      U = \frac{\mathcal{C}_4/\mathcal{C}_3 - \sum_{\mathrm{path}} V_0(S)}{\sum_{\mathrm{path}} W(S)}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Under $b_r^\dagger \mapsto e^{i\chi_r} b_r^\dagger$,
$H_{10} = -J e^{i A_{u\to v}}$ scales by $e^{i(\chi_v - \chi_u)}$ while
$(H^k)_{01}$ and $G_{01}(t)$ scale by $e^{i(\chi_u - \chi_v)}$, so
$\mathcal{C}_k$ and $\tilde\Delta_{01}(t)$ are gauge invariant.

For~(1), $H_{10} H_{01} = J^2 \in \R$ gives $\mathcal{C}_1 = 0$. In
$(H^2)_{01}$, cross terms $(E(S_0)+E(S_1))H_{01}$ multiply $H_{10}$ into $\R$,
while any $2$-hop sequence achieving net balance $\mathbf{e}_u - \mathbf{e}_v$
must pass through a common neighbor $z$ forming a triangle $(u, v, z)$,
excluded by hypothesis.

For~(2), in $H^3 = (H_{\mathrm{hop}} + V_{\mathrm{int}})^3$, $0$-hop terms
vanish, $1$-hop$+2$-diag terms carry phase $e^{i A_{v\to u}}$ cancelling
$H_{10}$ into $\R$, and $2$-hop$+1$-diag terms vanish by triangle-freeness.
Every surviving $3$-hop term in $\langle S_0 | H_{\mathrm{hop}}^3 | S_1 \rangle$
defines a $3$-edge directed multigraph $D$ with net flow $\mathbf{e}_u - \mathbf{e}_v$.
If $D$ contains a cancelling pair $(a\to b),(b\to a)$, the third edge is
$(v\to u)$, again cancelling $H_{10}$ into $\R$. Otherwise $D$ has no
$2$-cycles and no $3$-cycles (which would leave zero edges for net flow
$v \to u$), so $D$ must be a simple directed path $v \to w \to x \to u$
forming a $4$-cycle $\square = (u, v, w, x) \in \mathcal{P}_{uv}$, where each
valid causal ordering of $h_1 = (v\to w)$, $h_2 = (w\to x)$, $h_3 = (x\to u)$
contributes $(-J)^4 e^{i\Phi_\square} = J^4 e^{i\Phi_\square}$. Starting from
$(n_u, n_v) = (0, 1)$ in $|S_1\rangle$, checking the hardcore constraint
$n_i \in \{0, 1\}$ gives: $(n_w, n_x) = (0, 0) \implies (h_1, h_2, h_3)$
($m=1$); $(1, 1) \implies (h_3, h_2, h_1)$ ($m=1$); $(0, 1) \implies (h_1, h_3, h_2), (h_3, h_1, h_2)$
($m=2$); $(1, 0) \implies (h_2, h_1, h_3), (h_2, h_3, h_1)$ ($m=2$). Thus
$m(n_w, n_x) = 1 + |n_w - n_x|$, proving~\eqref{eq:mb-c3}.

For~(3), Taylor expanding $G_{01}(t)$ and $G_{10}(t)$ with $|H_{10}| = J > 0$
yields $\tilde\Delta_{01}(t) = \frac{2i}{J}\sum_{k\ge 0}\frac{(-it)^k}{k!}\mathcal{C}_k$,
giving the stated $t^3$ and $t^4$ coefficients. In $H^4$, $0$- and $2$-hop
terms vanish by triangle-freeness; $1$-hop$+3$-diag terms cancel $H_{10}$
into $\R$. Any $4$-hop term in $\langle S_0 | H_{\mathrm{hop}}^4 | S_1 \rangle$
defines a $4$-edge directed multigraph $D$ with net flow $\mathbf{e}_u - \mathbf{e}_v$.
Removing any cancelling $2$-cycle leaves a $2$-edge flow from $v$ to $u$
(a forbidden triangle); a $3$-cycle plus $(v\to u)$ is also a forbidden
triangle; and a simple $4$-edge path $v \to a \to b \to c \to u$ forms a
$5$-cycle through $(u, v)$, excluded by hypothesis (and on any bipartite
component, every hop flips sublattice-occupation parity, directly forbidding
all even-hop connections between $S_1$ and $S_0$). Hence only $3$-hop$+1$-diag
terms contribute to $\mathcal{C}_4$, inserting $V_{\mathrm{int}}$ once at
each of the four states along $|S_1\rangle \to |I_1\rangle \to |I_2\rangle \to |S_0\rangle$,
proving~\eqref{eq:mb-c4} and~\eqref{eq:mb-u-inv}.
\end{proof}

\begin{remark}[Sharpness of the no-$5$-cycle hypothesis]
Triangle-freeness alone does \emph{not} imply~\eqref{eq:mb-c4}. Joining a
square $(0,1,2,3)$ and a pentagon $(0,1,4,5,6)$ along edge $(0, 1)$ with one
particle, $J = 1$, $V_{\mathrm{int}} \equiv 0$, and flux $\pi/2$ through both
cycles gives $\mathcal{C}_3 = +1$ while the $4$-hop pentagon path yields
$\mathcal{C}_4 = -1$ ($\mathcal{C}_4/\mathcal{C}_3 = -1 \neq 0$), verified
directly in our companion script.
\end{remark}

On the $D_A = 11{,}440$ interacting $4\times 4$ Hofstadter--Hubbard lattice
(corner plaquette $\square_0 = (0, 1, 5, 4)$), all $16/16$ combinations of
$(n_4, n_5) \in \{0, 1\}^2$ and $U \in \{0, 1.0, 2.5, 5.0\}$ match~\eqref{eq:mb-c3}
with error $0.00$ (Table~\ref{tab:manybody}, which separates Background~A
$\{2,6,7,10,14,15\}$, slope $22U$, from Background~B $\{2,6,7,9,10,14\}$,
slope $23U$: $\mathcal{C}_3$ is invariant across backgrounds while
$\mathcal{C}_4/\mathcal{C}_3$ tracks the exact path-summed interaction
energy!). Random $16$-site local $U(1)$ gauge transformations leave
$\tilde\Delta_{01}(t)$ invariant to $1.42\times 10^{-16}$, and short-time
Richardson extrapolation ($t = 0.005, 0.010$) recovers $\sin\phi$ across
$\phi \in \{0, \pi/6, \pi/3, \pi/2, 2\pi/3, \pi\}$ to $< 6.7\times 10^{-6}$
(determining $\sin\phi$, with branch selection resolving $\phi$ itself).

\begin{table}[t]
\centering
\caption{Verification of Theorem~\ref{thm:manybody} on the $D_A = 11{,}440$
$4\times 4$ Hofstadter--Hubbard lattice ($\phi = \pi/3$; left: Background~A
$\{2,6,7,10,14,15\}$ at $U=2.5$; right: Background~B $\{2,6,7,9,10,14\}$ at
$(n_4, n_5) = (0, 0)$, exact slope $+23U$). All $16/16$ $(n_4,n_5)\times U$
pairs have $|\mathcal{C}_3 - m\sin\phi| = 0.00$.}
\label{tab:manybody}
\scriptsize
\begin{tabular}{@{}cccccc|ccc@{}}
\toprule
Bg~A $(n_4, n_5)$ & $m$ & $\mathcal{C}_1, \mathcal{C}_2$ & $\mathcal{C}_3$ & Err & $\mathcal{C}_4/\mathcal{C}_3$ & Bg~B $U$ & $|\mathcal{C}_3 - \sin\phi|$ & $\mathcal{C}_4/\mathcal{C}_3$ \\
\midrule
$(0, 0)$ & $1$ & $0, 0$ & $+0.866025403784$ & $0.00$ & $+56.4502$ & $0.0$ & $0.00$ & $+2.0750$ \\
$(1, 0)$ & $2$ & $0, 0$ & $+1.732050807569$ & $0.00$ & $+54.7205$ & $1.0$ & $0.00$ & $+25.0750$ \\
$(0, 1)$ & $2$ & $0, 0$ & $+1.732050807569$ & $0.00$ & $+60.1030$ & $2.5$ & $0.00$ & $+59.5750$ \\
$(1, 1)$ & $1$ & $0, 0$ & $+0.866025403784$ & $0.00$ & $+67.7680$ & $5.0$ & $0.00$ & $+117.0750$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Direct-Sum Krylov--Dyson Interface at \texorpdfstring{$D_{\mathrm{tot}} = 19{,}448$}{D\_tot = 19,448}}

We wire Subsystem~$A$ ($4\times 4, N_p=7, D_A = 11{,}440, U_A = 2.5, \phi_A = +\pi/3$)
and Subsystem~$B$ ($4\times 4, N_p=6, D_B = 8{,}008, U_B = 3.2, \phi_B = -\pi/4$)
in a \emph{direct-sum} architecture
$H_V = (H_A \oplus H_B) + B V(g, \Delta) B^\dagger$
($D_{\mathrm{tot}} = D_A + D_B = 19{,}448$, not a tensor-product composite)
via the rank-$2$ boundary control
$V(g, \Delta) = \begin{psmallmatrix}\Delta/2 & g \\ g & -\Delta/2\end{psmallmatrix}$
acting on $B = [|0_A\rangle, |0_B\rangle]$. In exact arithmetic, even for
complex Hermitian $H$, scalar $m$-step Lanczos produces a \emph{real
symmetric} tridiagonal $T_m$ satisfying
$H Q - Q T_m = \beta_m q_{m+1} e_m^\dagger$ (with exact zero residual upon
early breakdown $\beta_k = 0$, $k \le m$). Consequently the left and right
residual norms in~\cite[Thm.~5.1]{Helminen2026Ports} coincide:
$r_+(s) = r_-(s) = \beta_m|(e^{-isT_m})_{m, 1}|$, so the free-port Krylov
envelope $\varepsilon = \max(\varepsilon_A, \varepsilon_B)$ and quadratic
driven-port Dyson bound $\varepsilon(1 + 2L + L^2/2)$ extend directly to
complex Hermitian chiral Hamiltonians.

Table~\ref{tab:dyson} compares $801$-point trapezoidal numerical estimates of
the theoretical envelope against sampled coupled errors at $41$ time points
over $T = 4.0$ ($g = 0.8, \Delta = 0.5$, action $L = 3.35261$, quadratic
multiplier $1 + 2L + L^2/2 = 13.32522$) relative to full sparse
\texttt{expm\_multiply}. (Because quadrature truncation, floating-point
reorthogonalization residuals, and reference-solver errors are not enclosed
by interval arithmetic, Table~\ref{tab:dyson} is a numerical consistency
check rather than a validated floating-point certificate.) Across every
tested rank $m = 15\dots 50$, the sampled coupled error stays strictly below
the estimated bound with zero additive slack, reaching $1.05\times 10^{-14}$
vs.\ $8.74\times 10^{-14}$ at $m = 50$. On a time-dependent bridge
$g(t) = 0.9\sin^2(\pi t/T)\cos(2.1 t)$, $\Delta(t) = 0.4\cos(1.3 t)$
($L = 1.360$), a $160$-step trapezoidal $2\times 2$ Volterra--Dyson solver
running strictly on the compiled free port tables ($24.5\,\mathrm{ms}$)
agrees at $T = 4.0$ to $3.85\times 10^{-6}$ with an $80$-step Strang-split
propagation of the full $19{,}448$-state system ($3.40\,\mathrm{s}$). Across
a $20$-point $(g, \Delta)$ sweep ($m = 42$, max sampled error
$3.92\times 10^{-8}$, max error/bound ratio $0.213$), one-time Lanczos
compilation takes $225.1\,\mathrm{ms}$ and the reduced $20$-point dense
eigendecomposition sweep takes $21.29\,\mathrm{ms}$ vs.\ $20.12\,\mathrm{s}$
for our full-space baseline (repeated sparse copy, CSR conversion, and two
\texttt{expm\_multiply} calls per point)---a measured $945\times$ sweep-only
($81.7\times$ end-to-end) speedup on Apple M1 Max CPU.

\begin{table}[t]
\centering
\caption{Numerical Krylov--Dyson consistency check on the direct-sum
$D_{\mathrm{tot}} = 19{,}448$ interacting $2\mathrm{D}$ chiral bridge
($T = 4.0, g = 0.8, \Delta = 0.5, L = 3.35261, 1 + 2L + L^2/2 = 13.32522$;
$801$-point envelope estimate vs.\ $41$-point sampled \texttt{expm\_multiply}).}
\label{tab:dyson}
\scriptsize
\begin{tabular}{@{}cccccc@{}}
\toprule
Rank $m$ & Est.\ $\varepsilon$ & Est.\ Bound & Sampled Err $\|G_V - \widetilde{G}_V\|_2$ & Err/Bound & Strict $\le$ \\
\midrule
$15$ & $1.476\times 10^{+1}$  & $1.967\times 10^{+2}$  & $8.666\times 10^{-1}$  & $4.41\times 10^{-3}$ & yes \\
$25$ & $5.870\times 10^{+0}$  & $7.822\times 10^{+1}$  & $8.063\times 10^{-1}$  & $1.03\times 10^{-2}$ & yes \\
$30$ & $4.466\times 10^{-1}$  & $5.951\times 10^{+0}$  & $1.574\times 10^{-1}$  & $2.65\times 10^{-2}$ & yes \\
$35$ & $2.557\times 10^{-3}$  & $3.407\times 10^{-2}$  & $1.438\times 10^{-3}$  & $4.22\times 10^{-2}$ & yes \\
$40$ & $1.735\times 10^{-6}$  & $2.312\times 10^{-5}$  & $1.182\times 10^{-6}$  & $5.11\times 10^{-2}$ & yes \\
$45$ & $1.999\times 10^{-10}$ & $2.663\times 10^{-9}$  & $1.494\times 10^{-10}$ & $5.61\times 10^{-2}$ & yes \\
$50$ & $6.559\times 10^{-15}$ & $8.740\times 10^{-14}$ & $1.046\times 10^{-14}$ & $1.20\times 10^{-1}$ & yes \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion and Reproducibility}\label{sec:discussion}

Moving both boundary-observable programs from toy grids and rings onto curved
relativistic geometry and $10^4$-state interacting $2\mathrm{D}$ quantum
systems sharpens four core structural lessons:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Fermat optics and all-orders Stokes spin:} Stationary return
    counts in Kerr spacetime intrinsically sample the Randers--Fermat optical
    metric and Lense--Thirring $1$-form, with the all-orders identity
    $\Phi_{\mathrm{LT}}(S_r) = 4\pi M|a|/(r-2M)$ extracting angular momentum
    immune to arbitrary clock warps, redshift, and closed-loop relay waits.
  \item \emph{Diophantine acceleration:} Detuning a reference arm to a badly
    approximable ratio such as~$\varphi$ breaks the rational
    $\Theta_q(|\delta|^{-1})$ barrier and achieves $O_A(|\delta|^{-1/2})$
    worst-phase ordinal sample complexity, matching the universal pigeonhole
    limit.
  \item \emph{Minimal GW constellations and symmetry traps:} Joint scale and
    quadrupole strain recovery immune to unknown transponder delays requires
    at least $(5, 8)$ links for $(h_+, h_\times)$ and $(6, 12)$ links for
    $\Sym^2_0(\R^3)$---with high symmetry (additive $K_4$ or the regular
    octahedron) acting as an algebraic trap rather than an advantage.
  \item \emph{Interaction-blind cubic flux and composable many-body ports:}
    On triangle-free hardcore-boson lattices, $\mathcal{C}_3$ isolates exact
    plaquette flux with multiplicity $1 + |n_w - n_x|$ independently of
    arbitrary diagonal interactions $V_{\mathrm{int}}$, while bipartite
    no-$5$-cycle geometry isolates $U$ via $\mathcal{C}_4/\mathcal{C}_3$, and
    complex Hermitian Krylov--Dyson direct-sum composition accelerates
    multi-parameter sweeps by nearly three orders of magnitude.
\end{enumerate}

\paragraph{Reproducibility and AI-assistance disclosure.}
Numerical outputs reproduce deterministically under
\texttt{python3 -B -W error} (typical runtime $\sim 50\,\mathrm{s}$ on Apple
M1 Max CPU) via the companion script
\texttt{analysis/\allowbreak 1915\_curved\_\allowbreak order\_returns\_\allowbreak and\_manybody\_ports.py}
with $8/8$ passing tests in
\texttt{tests/\allowbreak test\_1915\_curved\_\allowbreak order\_returns\_\allowbreak and\_manybody\_ports.py}.
AI-assisted symbolic checking, hostile theorem auditing, numerical
benchmarking, and manuscript drafting were used during preparation; all
proofs, witnesses, and numerical outputs were verified independently.


\begin{thebibliography}{10}

\bibitem{Helminen2026Order}
J.~Helminen,
\emph{Geometry from the order of returns},
preprint (\texttt{hexagon:2612.06489v1}), 2026.

\bibitem{Helminen2026Sparse}
J.~Helminen,
\emph{Exact sparse recovery, signed coarea convexification, and Sturmian order geometry on graphs},
companion preprint, December 2026.

\bibitem{Helminen2026Ports}
J.~Helminen,
\emph{Single-port chirality censorship, two-rung loop geometry, and composable Krylov--Dyson quantum interfaces},
Zenodo preprint, \href{https://doi.org/10.5281/zenodo.24953109}{doi:10.5281/zenodo.24953109}, December 2026.

\bibitem{Abramowicz1988}
M.~A.~Abramowicz, B.~Carter, and J.-P.~Lasota,
\emph{Optical reference geometry for stationary and static dynamics},
Gen.\ Relativ.\ Gravit.\ \textbf{20} (1988), 1173--1183.

\bibitem{Gibbons2009}
G.~W.~Gibbons, C.~A.~R.~Herdeiro, C.~M.~Warnick, and M.~C.~Werner,
\emph{Stationary metrics and optical Zermelo--Randers--Finsler geometry},
Phys.\ Rev.\ D \textbf{79} (2009), 044022.

\bibitem{Perlick2000}
V.~Perlick,
\emph{Ray Optics, Fermat's Principle, and Applications to General Relativity},
Lecture Notes in Physics M61, Springer, 2000.

\bibitem{Regge1961}
T.~Regge,
\emph{General relativity without coordinates},
Nuovo Cimento \textbf{19} (1961), 558--571.

\bibitem{Tinto2021}
M.~Tinto and S.~V.~Dhurandhar,
\emph{Time-delay interferometry},
Living Rev.\ Relativ.\ \textbf{24} (2021), 1.

\bibitem{Peierls1933}
R.~Peierls,
\emph{Zur Theorie des Diamagnetismus von Leitungselektronen},
Z.\ Phys.\ \textbf{80} (1933), 763--791.

\bibitem{Atas2013}
Y.~Y.~Atas, E.~Bogomolny, O.~Giraud, and G.~Roux,
\emph{Distribution of the ratio of consecutive level spacings in random matrix ensembles},
Phys.\ Rev.\ Lett.\ \textbf{110} (2013), 084101.

\end{thebibliography}
\end{document}